%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[nomath]{lmodern}
\fi
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{25,58,90}
\definecolor{sea}{RGB}{3,111,100}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={A rational planar cubic vector field with exactly 30 limit cycles},
  pdfsubject={Hilbert's sixteenth problem for planar polynomial vector fields},
  pdfkeywords={limit cycles, Abelian integrals, cubic vector fields, validated numerics},
 bookmarksnumbered=true}
\title{A rational planar cubic vector field\\[2pt] with exactly 30 limit cycles}
\author{}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@cycles{%
 \def\@oddhead{\small\color{ink}A rational cubic with exactly 30 limit cycles\hfill\thepage}%
 \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{%
  \noindent{\color{ink}\LARGE\bfseries\@title\par}%
  \ifx\@author\@empty\else\medskip\noindent{\large\@author\par}\fi
  \medskip}
\makeatother
\begin{document}
\thispagestyle{plain}
\maketitle
\input{proof/introduction}
\input{proof/data}
\input{proof/mechanism}
\input{proof/geometry}
\input{proof/affine}
\input{proof/finite}
\clearpage
\input{proof/finiteflow}
\clearpage
\input{proof/infinity}
\clearpage
\input{proof/assembly}
\input{proof/nearby}
\appendix
\input{proof/formal}

\input{proof/references}
\end{document}

%% file: proof/introduction.tex
\input{abstract}

{\small\noindent\textit{Keywords}\quad Limit cycles, Abelian integrals,
planar cubic systems, Hilbert's sixteenth problem\par
\par}
\section*{Introduction}
How many limit cycles can a planar polynomial vector field have,
and how can they be arranged? These are the questions in the second
part of Hilbert's sixteenth problem~\cite{Hilbert}. Let
$\mathcal H(n)$ denote the supremum of the number of limit cycles for
fields of degree at most $n$. We give a field for which one can count
\emph{all} periodic orbits. We count the image of each nonconstant
periodic solution once.

\begin{theorem}\label{thm}
The field \eqref{field} with the rational parameters in
Table~\ref{tab:parameters} has exactly 30 periodic orbits.
All are hyperbolic limit cycles. Fifteen attract and fifteen repel.
Thirteen nested cycles surround two disjoint nests of ten and seven.
\end{theorem}

Define a quartic $H$ and a quadratic $\widehat D$ by
\begin{align*}
 H={}&x^2-by^2+ux^3+vx^2y+y^3\\
 &-\big((y-px)(y-kx)-\ell x^2\big)^2-g^2 x^2(y-px)^2,\\
 \widehat D={}&C+Lx+Ny+Xx^2+Yxy+Ty^2+10^{-65}(x^2+y^2).
\end{align*}
The explicit system is
\begin{equation}\tag{1}\label{field}
 \boxed{\displaystyle\quad
 \dot x=-H_y+10^{-1000}\int_0^x\widehat D(s,y)\,ds,\qquad
 \dot y=H_x.\quad}
\end{equation}
Write $B(x,y)$ for the integral in \eqref{field} and
$W_\epsilon=(-H_y+\epsilon B,H_x)$. The theorem holds for
$W_\epsilon$ whenever $0<|\epsilon|\le10^{-1000}$.
For the displayed field, the conclusion persists under independent
changes of at most $10^{-1250}$ in each of the 20 coefficients,
including the two constant terms (Corollary~\ref{cor:box}).
The degree-at-most convention makes $\mathcal H(n)\ge30$ a
consequence for every $n\ge3$.

The chief obstacle to an exact count is that a closed trajectory
could follow a saddle connection for an arbitrarily long time.
We bound its variation in $H$ by integrating along the curve.
What matters is the number of times a line can cut the curve,
which the degree of the field controls.
\clearpage

\subsection*{Lower bounds and first-order perturbation theory}
Global cubic examples progressed from 11 cycles
\cite{LH87} to 12 \cite{YH04,YH05} and 13 \cite{Li,YHLY10}.
Thirteen is the strongest refereed cubic lower bound we
have identified. Table~1 of Gasull and Santana~\cite{GS25}
lists 13 for cubics and 28 for quartics~\cite{PT19}.
For the history and for constructions in higher degrees, see
\cite{Ilyashenko,LiSurvey,HL12}.

Local cyclicity asks how many small cycles can emerge near one
equilibrium. Torregrosa~\cite[\S1]{T25} reviews the earlier
claims of 11 and 12~\cite{Z95,YT14} and the subsequent proofs,
including the proof for 12 in~\cite{GGT21}. Theorems~1.1
and~1.2 of~\cite{T25} give 12 small cycles by perturbing
centers at exceptional parameter values in two further cubic
families. Our cycles occupy several different annuli.

For a polynomial perturbation of a polynomial Hamiltonian field,
the first variation of the return map in the energy coordinate
is an Abelian integral on each regular oval.
A simple zero gives a hyperbolic cycle for sufficiently small
nonzero perturbations~\cite{Pontryagin,ChristopherLi,HanYu}.
Arnol'd's weakened problem~\cite{Arnold} asks for bounds on
isolated zeros of such integrals. Even a complete census of these
zeros on the regular ovals leaves open what happens near
critical levels and at infinity~\cite{Roussarie}.

\subsection*{Recent constructions and the present contribution}
Three unrefereed Hexagon preprints report larger cubic lower bounds.
Besevic~\cite{B16,B21} presents certificates for 16 and 21
hyperbolic cycles.
Gerko~\cite{Gerko} gives a Lean proof of at least 28 limit
cycles, leaving hyperbolicity and an upper bound for that field open.
Our construction takes two ideas from Gerko. Section~7 of~\cite{Gerko}
uses a pencil of lines and Newton sums to pair inner and outer
integrals. A small quadratic term in the divergence also gives
a distant outer zero, at energy about $1.1\cdot10^9$.
Building on that design, Besevic~\cite{B21} finds nine pairs,
uses Gr\"onwall estimates to prove hyperbolicity and treats an
outer cycle at energy about $1.28\cdot10^{16}$ by an angular
return map. Besevic also reports 29 cycles for a quartic~\cite{B29}.

Here five more zeros occur across the lowest saddle from the
paired ovals. We continue logarithmic solutions of a
Picard--Fuchs system across the lowest and highest saddles
and compare the two calculations at the middle saddle. For this
different field we prove an exact count, hyperbolicity of all
30 cycles and persistence in a stated coefficient box.
The partial Lean verification in Appendix~\ref{sec:lean}
does not supersede Gerko's formal lower-bound proof.

\paragraph{Computer-assisted precedents.}
Johnson~\cite[Table~2]{Johnson} validates sign changes of
pseudo-Abelian integrals for a perturbation of an integrable,
non-Hamiltonian quartic system. By symmetry, six sign changes
on one annulus and one on another yield at least
$4\cdot6+2\cdot1=26$ cycles. Here the unperturbed system
is Hamiltonian and we also exclude further periodic orbits.
Galias and Tucker~\cite{GT} prove an exact count of four for the
quadratic Songling system. Related methods validate integrals
\cite{JT,BBJT} or their Chebyshev property~\cite{FTV}.
For the principles of validated numerics see~\cite{Tucker}.

\paragraph{Plan of the proof.}
Sections~\ref{sec:data} and~\ref{sec:structure} give the field
and explain the choice of heights. Sections~\ref{sec:rationalcritical}--\ref{sec:finite}
identify the ovals and certify bounds on the Abelian integrals.
Section~\ref{sec:exhaustflow} uses these bounds to trap one
orbit per interval and exclude all others at bounded heights.
Section~\ref{sec:exhaustfar} covers the unbounded region.
Sections~\ref{sec:computations} and~\ref{sec:nearby} establish
the nesting and persistence. Numbered lemmas identify the
computational inputs to the argument.
\clearpage

%% file: abstract.tex
\begin{abstract}
We construct a rational planar cubic vector field with exactly 30
periodic orbits, all hyperbolic. Thirteen nested cycles surround
two disjoint nests of ten and seven. We perturb a cubic Hamiltonian
field with quartic Hamiltonian, using Gerko's pairing of Abelian
integrals on nested ovals. We solve a Picard--Fuchs system using
logarithmic series at the saddles. Interval bounds isolate
29 simple zeros at bounded heights. A bound on orbit length, independent of
the period, controls the variation of the Hamiltonian even near a
separatrix. This permits an exhaustive count. An angular return map
gives the remaining cycle near infinity. The count and configuration
persist throughout an explicit box in the 20 coefficients.
In particular, $\mathcal H(3)\ge30$ and $\mathcal H(4)\ge30$.
\end{abstract}

%% file: proof/data.tex
\section{The coefficients}\label{sec:data}

Each entry in Table~\ref{tab:parameters} is an exact terminating decimal.
Spaces separate groups of ten digits. The file \texttt{parameters.txt}
lists the same 13 values in table order.
\begin{center}
\refstepcounter{table}\label{tab:parameters}
{\small\textcolor{ink}{Table \thetable. Parameters of $H$ (first seven rows)
and of $\widehat D$ (last six rows).}}\par\smallskip
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.28}
\resizebox{.98\linewidth}{!}{\input{proof/table}}
\end{center}

For an expanded form, set $a=p+k$, $d=pk-\ell$ and
\begin{align*}
 f_0&=-(d^2+g^2p^2),& f_1&=2(ad+g^2p),\\
 f_2&=-(a^2+2d+g^2),& f_3&=2a .
\end{align*}
The quartic terms of $H$ are $f_0 x^4+f_1x^3y+f_2x^2y^2+f_3xy^3-y^4$.
Write $\delta=10^{-1000}$ and $\eta=10^{-65}$.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lll@{}}
\toprule
Monomial\hspace{2em}& Coefficient in $\dot x$\hspace{4em} & Coefficient in $\dot y$\\
\midrule
$x$   & $\delta C$                     & $2$\\
$y$   & $2b$                            & $0$\\
$x^2$ & $-v+\delta L/2$                 & $3u$\\
$xy$  & $\delta N$                      & $2v$\\
$y^2$ & $-3$                            & $0$\\
$x^3$ & $-f_1+\delta(X+\eta)/3$         & $4f_0$\\
$x^2y$& $-2f_2+\delta Y/2$              & $3f_1$\\
$xy^2$& $-3f_3+\delta(T+\eta)$          & $2f_2$\\
$y^3$ & $4$                             & $f_3$\\
\bottomrule
\end{tabular}
\end{center}
\begin{lemma}[Expansion and coefficient bounds]\label{lem:coeff}
For Table~\ref{tab:parameters}, the two columns above give
\eqref{field} with zero constant terms. The sums of absolute
coefficients of $B$, $H_x$ and $H_y$ are less than $1$, $100$
and $100$, respectively.
\end{lemma}
The exact check in \texttt{cubic30.py} compares the two forms
on a $4\times4$ grid and sums the absolute coefficients.
The grid determines both cubics uniquely, and the $y^3$
coefficient of $\dot x$ proves the degree is three.

\paragraph{Origin of the data.}
The candidate in \texttt{research/Cubic30/Fixed/cand29.txt}, rounded
to 80 decimal places, gives Table~\ref{tab:parameters}. The next
section explains the fit. The proof uses only the rounded rationals
and the prescribed shift $\eta$. In ordinary double precision,
adding $\delta B$ to the Hamiltonian field can erase the change in
a coefficient altogether.
\clearpage

%% file: proof/table.tex
\small\begin{tabular}{@{}cl@{}}\toprule
$p$ & {\ttfamily \phantom{-}0.9639443631\,6647030320\,4097042446\,4198420317\,7132489309\,1418678134\,7441637434\,4570798802}\\
$k$ & {\ttfamily \phantom{-}0.9875475240\,0807997597\,6058277678\,9084544023\,4792391964\,4961423766\,2846858751\,3051335516}\\
$g$ & {\ttfamily \phantom{-}0.3988472378\,0803244943\,8829975167\,4342880590\,6055961134\,4298246382\,3502320004\,4763131221}\\
$\ell$ & {\ttfamily \phantom{-}0.0693711823\,2547848164\,1905171781\,9667581661\,3584883901\,2237567064\,9716938434\,3350741133}\\
$u$ & {\ttfamily \phantom{-}1.8817406390\,4620036008\,7573973163\,1486983047\,4756610642\,9210004871\,8186356955\,0973827251}\\
$v$ & {\ttfamily -2.8522764951\,6672233340\,8559757452\,7831715324\,8692606127\,5129989268\,1512640905\,5902732588}\\
$b$ & {\ttfamily \phantom{-}0.0853889923\,5925657697\,7100816895\,7550000000\,0000000000\,0000000000\,0000000000\,0000000000}\\
\midrule
$L$ & {\ttfamily \phantom{-}0.0799388153\,2078384324\,6662084921\,0123488799\,8245764169\,2372929978\,6548986731\,9081289183}\\
$N$ & {\ttfamily \phantom{-}0.0138912186\,7828105636\,8983516275\,7946344123\,0129583510\,3306594772\,7987495241\,6594456693}\\
$X$ & {\ttfamily \phantom{-}0.7786016436\,3250859556\,3286024279\,7200000000\,0000000000\,0000000000\,0000000000\,0000000000}\\
$Y$ & {\ttfamily -0.5833298706\,9480619511\,4998639386\,9617800543\,3235610834\,0742621626\,8247116219\,1471045836}\\
$T$ & {\ttfamily -0.2166160478\,6643821454\,4220114063\,5303270083\,1238837984\,0042886464\,7722318257\,5744437821}\\
$C$ & {\ttfamily \phantom{-}0.0000000000\,0000000000\,0000000000\,0000000000\,8547699303\,6271488716\,1907039275\,6975907650}\\
\bottomrule\end{tabular}

%% file: proof/mechanism.tex
\section{How the cycles arise}\label{sec:structure}
\subsection*{The return displacement and its sign}
Let $\Omega_h$ be the bounded disk inside a regular oval of $H=h$.
Define the Abelian integral $I$ and its normalization $P$ by
\[
 I(h)=\int_{\Omega_h}\widehat D\,dx\,dy
     =\oint_{\partial\Omega_h}^{\mathrm{ccw}} B\,dy,
 \qquad P(h)=I(h)/(2\pi).
\]
Set $\sigma=+1$ if the disk expands as $h$ increases and $-1$
if it shrinks. The Hamiltonian velocity $(-H_y,H_x)$ orients
the oval counterclockwise in the first case and clockwise in
the second. Along a perturbed trajectory $dH=\epsilon B\,dy$.
On a section parametrized by $h$, the first return thus satisfies
\[
     h_{\rm ret}-h=\epsilon\,\mathcal M(h)+O(\epsilon^2),
      \qquad \mathcal M(h)=\sigma I(h).
\]
Here $\mathcal M$ is the first-order Melnikov function. This
expansion holds locally about each regular oval. At a collapsing
oval or a saddle, $P$ will denote the one-sided limit on the
specified family.

\subsection*{Seven families of ovals}
The quartic has a minimum $c$, three saddles $A,B,C$ in order
of increasing height, and three maxima. The pocket around $c$
is the only family with $\sigma=+1$. Figure~\ref{fig:nesting}
and Table~\ref{tab:counts} give the configuration and counts.

\begin{center}
\refstepcounter{figure}\label{fig:nesting}
\includegraphics[width=.96\linewidth]{proof/nesting.pdf}\\[2pt]
\small\textcolor{ink}{Figure \thefigure. Nesting of the 30 cycles. Shapes and distances are schematic.}
\end{center}

\begin{center}
\refstepcounter{table}\label{tab:counts}
{\small\textcolor{ink}{Table \thetable. Cycle counts by family and stability for
$\epsilon>0$.}}\par\smallskip
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrrr@{}}
\toprule
Ovals of the unperturbed system & Attracting & Repelling & Total\\
\midrule
Outer family, including the most distant cycle & 6 & 7 & 13\\
Inner family around the minimum (pocket) & 5 & 5 & 10\\
Merged family around all three maxima & 3 & 2 & 5\\
Lobe around the two high maxima (cap) & 1 & 1 & 2\\
Each of the three single-maximum families & 0 & 0 & 0\\
\midrule
\textbf{Total}&\textbf{15}&\textbf{15}&\textbf{30}\\
\bottomrule
\end{tabular}
\end{center}
As the height increases through $H(A)=0$, the inner and outer
ovals give way to a single oval enclosing all three maxima.
At $H(B)$ the merged disk divides into a low lobe and a cap.
At $H(C)$ the cap divides in turn. We will find five cycles
on the merged family and two on the cap.
\clearpage

\begin{center}
\refstepcounter{figure}\label{fig:levels}
\includegraphics[width=\linewidth]{proof/levels.pdf}\par\smallskip
\begin{minipage}{.98\linewidth}
\small\color{ink}Figure \thefigure. Selected levels of $H$. The
shaded region has $H>0$, with a darker shade above the positive
saddle height in each key. In (a) the three unlabeled dots are
maxima. Panel (b) enlarges the origin neighborhood 200 times.
The zero level crosses at $A$ and bounds the pocket around $c$.
The dashed oval and dashed arcs in (b) belong to the inner and
outer components of the same negative level.
\end{minipage}
\end{center}

\subsection*{Ten pairs below the loop}
For $H(c)<h<0$ the two nested ovals in Figure~\ref{fig:levels}(b)
give
\[
        P_{\rm outer}(h)=\mathcal T(h)-P_{\rm pocket}(h),
         \qquad \mathcal T(h)=\frac{C_0+C_1h}{2\pi}.
\]
With a zero affine sum, a single zero in height would select
two different ovals. We fitted both affine coefficients to zero
and imposed nine conditions $P_{\rm pocket}(-2^{-j})=0$ for
$j=25,\ldots,33$, before rounding and adding $\eta(x^2+y^2)$.
The resulting $\mathcal T$ lies between $1.55\cdot10^{-61}$
and $1.56\cdot10^{-61}$. Each outer partner is now a crossing
of the graph of $P_{\rm pocket}$ with the line $\mathcal T$.
The small offset suggests pairing, but the crossings still have
to be proved.

Lemma~\ref{lem:bands} verifies that the nine pocket zeros miss
their dyadic targets by less than $1.1\cdot10^{-28}$ and that
a tenth occurs near $-1.7151\cdot10^{-6}$. Each of the ten has
an outer partner within $6\cdot10^{-9}$ in relative height.
Figure~\ref{fig:integrals}(a) shows why they are visually
inseparable. For related questions of simultaneous bifurcation
on different annuli of a perturbed pendulum see
Gasull, Geyer and Ma\~nosas~\cite{GasullGeyerManosas}.
\clearpage

\subsection*{From the inner loop to the merged family}
Near a saddle loop an Abelian integral can contain
$h\log|h|$ terms~\cite{RoussarieLoop,HanLoop}. At $A$ write
\[
 P_{\rm pocket}(h)=f(h)+g(h)\log|h|,\qquad g(0)=0,
\]
with $f,g$ analytic. At the nine target heights the logarithms
are $-j\log2$. The fit therefore balances the analytic and
logarithmic parts on several distinct scales approaching the
loop. The series has a second use. Just below zero the
superlevel set is the outer disk with the pocket removed.
Just above zero it is the merged disk. Its integral has the
same series coefficients on both sides of the saddle, so
\[
 P_{\rm merged}(h)=\mathcal T(h)-2\bigl(f(h)+g(h)\log h\bigr)
 \qquad (h>0\ \text{small}).
\]
Changing the sign of $h$ reverses only the odd powers in the
series. Thus the cancellations can recur on the other side
without a one-to-one reflection of the zeros. There are five
positive zeros, from $6.09\cdot10^{-11}$ to $3.19\cdot10^{-6}$.
Section~\ref{sec:finite} proves the matching and counts the crossings.

\paragraph{The cap.}
The density is about $-87$ and $+87$ at the two high maxima.
Their integrals have opposite signs and nearly cancel where
the disks meet at $C$. Continuing their sum downwards gives a
negative cap integral at $C$, positive values between the two
crossings, and a negative value at $B$. The crossings are near
$25.18811$ and $62.99398$. None of the three disks around
individual maxima contributes a zero on its open family.

\subsection*{Three outer zeros without pocket partners}
At $H(c)$ the pocket integral vanishes with positive derivative.
It first reaches the small positive line $\mathcal T$ only about
$2.9\cdot10^{-38}$ higher. This gives one extra outer zero.
Below $H(c)$ the outer oval continues on its own, with a zero
near $-0.18496$. The last zero is much farther away.

To see its scale, put $t=\sqrt{512/(-h)}$ and write the scaled
outer integral as $J(t)=I(h)/(-h)=c_0+c_1t+O(t^2)$. In the
notation of Table~\ref{tab:parameters},
\[
 c_0=\frac{\pi}{2g\ell}
 \left[X+pY+(p^2+\ell)T+(1+p^2+\ell)\eta\right].
\]
The first three terms in brackets sum to less than
$3\cdot10^{-82}$ in absolute value. Thus the design choice
$\eta=10^{-65}$ sets the sign and size of $c_0$ while keeping
$\mathcal T$ small. With $c_0\approx1.13\cdot10^{-63}$ and
$c_1\approx-4.21\cdot10^{-4}$ the linear balance predicts
\[
       -h\approx 512\,c_1^2/c_0^2\approx 7.04\cdot10^{121}.
\]
The radius is of order $10^{30}$. For the general phenomenon
of bifurcation at infinity see Blows and Rousseau~\cite{BlowsRousseau}.
Section~\ref{sec:exhaustfar} bounds the full return map on a
neighborhood of infinity, giving uniqueness there.

\clearpage
\begin{center}
\refstepcounter{figure}\label{fig:integrals}
\includegraphics[width=\linewidth]{proof/integrals.pdf}\par\medskip
\begin{minipage}{.98\linewidth}
\small\color{ink}Figure \thefigure. Normalized Abelian integrals
$P$ on selected height intervals. Circles mark zeros. Each
circle in (a) represents two distinct heights. In (a,b) the
coordinates are $\log_{10}|h|$ and
$\operatorname{sgn}(P)\log_{10}(1+10^{58}|P|)$, with ticks
labeled by $|h|$ and $P$. Panels (c--e) show the three unpaired
outer zeros. In (f,g) lowest, second and highest refer to the
enclosed maximum. The curves join illustrative numerical samples.
Table~\ref{tab:intervals} and~\eqref{farbracket} give the certified brackets.
\end{minipage}
\end{center}
\clearpage

%% file: proof/geometry.tex
\section{Critical points and families of ovals}
\label{sec:rationalcritical}

The critical values of $H$ determine where ovals appear, split or
disappear. We first locate the critical points, then follow the
superlevel sets as $h$ increases. All heights refer to the original
$H$ of \eqref{field}. Write $H_4$ for its homogeneous part of degree
four. In the slope coordinate $s=x/y$ put
\[
 V=s^2-b,\qquad U=1+vs^2+us^3,\qquad
 F=((1-ps)(1-ks)-\ell s^2)^2+g^2s^2(1-ps)^2 .
\]
Thus $H(sy,y)=y^2(V+yU-y^2F)$.

\begin{lemma}[Bounds on the Hamiltonian and density]\label{lem:quartic}
For the parameters of Table~\ref{tab:parameters}, the coefficients of
$H$ and $\widehat D$ have absolute value less than $10$ and $1$,
respectively. We have $0.08<b<0.09$ and
\[
 H_4(z)<-10^{-5}\quad (|z|_\infty=1),\qquad
 U>\tfrac12,\quad U^2+4VF>\tfrac1{100}\quad (|s|\le\sqrt b).
\]
\end{lemma}
\begin{proof}
On the sides of the unit square $\{|z|_\infty\le1\}$, $-H_4$
is given by $F$ or its coefficient reversal.
The script \texttt{barriers.py} encloses both polynomials on
intervals of length $1/4000$ in $[-1,1]$ and tests the two
inequalities for the inner loop on intervals of length $1/2000$
in $[-0.3,0.3]$. It uses outward rounding to multiples of
$10^{-90}$. The coefficient checks are in \texttt{barriers.py}
and \texttt{geometry.py}.
\end{proof}

\begin{lemma}[Real critical points]\label{lem:critical}
The origin $A$ is a saddle at height zero. There are six other
real critical points, listed below in order of height. Row $j$
places $x/y$ in $10^{-3}(j,j+1)$.
\[
\begin{array}{rll}
 j&\text{critical point}& H\\\hline
 -10&\text{minimum }c&(-0.0001050,-0.0001049)\\
 -355&\text{saddle }B&(0.0011666,0.0011667)\\
 1034&\text{maximum}&(24.93,24.94)\\
 1014&\text{saddle }C&(78.91,78.92)\\
 788&\text{maximum}&(492.37,492.38)\\
 1374&\text{maximum}&(492.85,492.86)
\end{array}
\]
At every critical point $z_i$, $|z_i|_\infty<24$ and the least
singular value of $H''(z_i)$ exceeds $0.05$. Distinct critical
heights differ by more than $10^{-5}$. At each extremum
$|\widehat D(z_i)|>10^{-24}$. In particular
$2.6\cdot10^{-24}<\widehat D(c)<2.7\cdot10^{-24}$.
At the two high maxima, in order of height, $\widehat D$
lies in $(-88,-86)$ and $(86,88)$.
\end{lemma}

\begin{proof}
The Hessian at $A$ is $\operatorname{diag}(2,-2b)$. To find
points off the $x$-axis, write $(f_2,f_3,f_4)=(V,U,-F)$.
At $(sy,y)$ the two entries of $\nabla H/y$ are quadratics in
$y$ with coefficient rows $(f_m')_{m=2}^4$ and
$(mf_m-s f_m')_{m=2}^4$. At a critical point their cross
product $(a_0,a_1,a_2)$ is a multiple of $(1,y,y^2)$, possibly
zero. Thus $R=a_1^2-a_0a_2=0$. Conversely, at a root with
$a_0\ne0$, set $y=a_1/a_0$ and $x=sy$.

The script \texttt{barriers.py} checks opposite endpoint signs
of $R$ on each slope interval and bisects $90$ times. Division
of $R$ by the six linear factors, using the refined intervals,
leaves a quadratic with negative discriminant. This proves
exhaustion and simplicity of the six real roots. At each root
the script excludes $a_0=0$ and $y=0$ and encloses the height,
Hessian determinant and $H_{xx}$. Swapping $x$ and $y$ gives
the polynomial $s^8R(1/s)$. Its nonzero constant term excludes
further points on the $x$-axis.

For sharper bounds, \texttt{geometry.py} takes a Newton iterate
$z_0$ and an approximate inverse Hessian $S$ at each nonzero
point. On the square $|z-z_0|_\infty\le\rho=2^{-430}$ it checks
$\|\mathrm{Id}-SH''(z)\|_\infty<1/2$ and at the center
$|S\nabla H(z_0)|_\infty<\rho/2$. Thus $S$ is invertible and
$z\mapsto z-S\nabla H(z)$ contracts the square into itself.
The six disjoint squares and $A$ exhaust the real critical points.
Interval evaluation gives the density bounds. Dividing
$|\det H''|$ by the sum of the absolute entries of $H''$ gives
a lower bound on its least singular value.
\end{proof}

\paragraph{Oval families.}
The loop at $A$ encloses the minimum. Indeed, by
Lemma~\ref{lem:quartic} the inequalities
\[
 |s|<\sqrt b,\qquad 0<y<
 \frac{-2V(s)}{U(s)+\sqrt{U(s)^2+4V(s)F(s)}},\qquad x=sy
\]
describe a bounded open disk with $H<0$. The upper bound on $y$
is the smaller root of $V+yU-y^2F=0$ and tends to zero as
$s\to\pm\sqrt b$. The boundary thus lies on $H=0$ and passes
through $A$. The minimum in the closed disk is attained in its
interior, so it must be $c$.

Since $H_4<0$ away from the origin, $H$ decreases radially to
$-\infty$ outside a large disk. At very negative heights the
superlevel set $\{H\ge h\}$ is therefore a disk. Its topology
stays constant up to the minimum. Passing the minimum cuts out
an interior disk, the \emph{pocket}. Hence for $H(c)<h<0$ there
are two nested boundary ovals. The outer oval passes regularly
through height $H(c)$ because it does not meet the minimum.

For $h>0$ the minimum belongs to the unbounded component of
$\{H<h\}$ via the disk above, the origin and the negative $y$-axis.
This component is unique since $H\to-\infty$ at infinity. A
bounded component would contain another minimum. Thus the
complement of $\{H\ge h\}$ is connected, and at a regular height
each superlevel component is a disk. By Morse theory their number
is the Euler characteristic, the number of maxima above $h$ minus
the number of saddles above $h$. There is one \emph{merged} disk
for $0<h<H(B)$, then two disks up to the lowest maximum. One
collapses there by the Morse lemma. Thus both high maxima lie
in the other disk, the \emph{cap}, which splits at $H(C)$.
Each open interval of regular heights on one family sweeps out
an annulus. Annuli from distinct families or disjoint height
intervals have disjoint interiors.

\paragraph{Control away from the critical points.}
To compare trajectories with ovals in
Section~\ref{sec:exhaustflow}, we need a lower bound on the
gradient away from the critical points. Unsubscripted vector
norms are Euclidean.

\begin{lemma}[Small gradients]\label{lem:gradient}
For the rational Hamiltonian and $z\in\mathbb R^2$,
\begin{equation}\label{eq:small-gradient}
 |\nabla H(z)|\le 10^{-100}\quad\Longrightarrow\quad
 |z-z_i|<10^{-50}\quad\text{for some critical point }z_i .
\end{equation}
If $|z-z_i|\le10^{-50}$ then $|H(z)-H(z_i)|<10^{-93}$.
\end{lemma}
\begin{proof}
On $|z|_\infty\le10^{-4}$, Lemma~\ref{lem:quartic} bounds
the difference between $\nabla H(z)$ and $(2x,-2by)$
by $10^3|z|_\infty^2$. Hence $|\nabla H(z)|\ge0.06|z|_\infty$,
which suffices there. Elsewhere choose $(x,y)=(st,t)$ or $(t,st)$
with $|s|\le1$ and $|t|\ge10^{-4}$. Write the gradient components
in chart order, divided by $t$, as
\[
 f=f_0(s)+f_1(s)t+f_2(s)t^2,\qquad
 q=q_0(s)+q_1(s)t+q_2(s)t^2.
\]
As in the proof of Lemma~\ref{lem:critical}, let $(a_0,a_1,a_2)$
be the cross product of the two coefficient rows and
$R=a_1^2-a_0a_2$. In both charts \texttt{barriers.py} checks
\begin{gather*}
 R(s)=Q(s)\prod_{i=1}^6(s-s_i),\qquad
 |Q(s)|>10^{-6}\quad(s\in\mathbb R),\\
 |s_i-s_j|>1/100\quad(i\ne j),\qquad |a_0(s_i)|>1/2000.
\end{gather*}
The $s_i$ are the slopes of the nonzero critical points, reciprocal
between charts. Completing the square after division by the six
linear factors gives the uniform bound on $|Q|$.

On $[-2,2]$ each coefficient $f_j,q_j$ and its first derivative
has magnitude at most $10^3$ by the coefficient bound on $H$.
Thus $|a_0|,|a_1|\le 2\cdot10^6$ and
$|a_0'|,|a_1'|\le4\cdot10^6$. Suppose $0<\gamma=|\nabla H(z)|\le10^{-100}$.
Both expressions
\[
 a_1-a_0t=f_2q-q_2f,\qquad a_2-a_0t^2=q_1 f-f_1q
\]
have magnitude at most $2\cdot10^3\gamma/|t|$. Therefore
\[
 |R|\le |a_1-a_0t|(|a_1|+|a_0t|)+|a_0|\,|a_2-a_0t^2|<10^{15}\gamma .
\]
Choose a closest slope $s_i$. The other five distances are at
least $1/200$, so $|s-s_i|\le10^{18}|R|<10^{-67}$. Hence
$|a_0(s)|>10^{-4}$. With $t_i=a_1(s_i)/a_0(s_i)$ this gives
\[
 |t-t_i|\le 10^4\left(2\cdot10^7\gamma+
              4\cdot10^6(1+|t_i|)|s-s_i|\right)<10^{-54}.
\]
Returning to Cartesian coordinates proves \eqref{eq:small-gradient}.

On each critical ball of radius $10^{-50}$ the Hessian norm
is less than $10^7$ by the coefficient and coordinate bounds.
Thus the height there differs from the critical height by less
than $10^{-93}$.
\end{proof}

\paragraph{Critical points over $\mathbb C$.}
We also need the directions at infinity and the dimension of the
algebra used to construct the Picard--Fuchs system.
\begin{lemma}[Global Milnor number]\label{lem:milnor}
The binary quartic $H_4$ has four distinct complex linear factors,
and $\dim_{\mathbb C}\mathbb C[x,y]/(H_x,H_y)=9$.
\end{lemma}
\begin{proof}
In the coordinate $z=y/x$, the zeros of $H_4(1,z)$ solve
$(z-p)(z-k\pm ig)=\ell$. The two quadratics have no common
root since $g,\ell>0$. Each discriminant
$(p-k\pm ig)^2+4\ell$ has nonzero imaginary part since $p\ne k$.
Thus $H_4$ is squarefree, and by Euler's identity its derivatives
have no common projective zero. The cubics $H_x$ and $H_y$
therefore have no intersection at infinity and no common curve
component. B\'ezout's theorem gives $3\cdot3=9$ intersections
counted with multiplicity, the dimension of the quotient algebra.
\end{proof}

%% file: proof/affine.tex
\section{The affine sum of the pocket and outer integrals}
\label{sec:affine-trace}

The following identity reduces the calculation of two Abelian
integrals to one. We use Gerko's argument with a pencil of lines
and Newton's identities~\cite[\S7]{Gerko}, then compute the
coefficients for the present field.

\begin{lemma}[Affine sum]\label{lem:pairing}
For $H(c)<h<0$ let $I_p(h)$ and $I_o(h)$ be the integrals of
$\widehat D$ over the pocket and outer disks, respectively,
with positive area measure. Then
\[
 I_p(h)+I_o(h)=C_0+C_1h.
\]
The same conclusion holds, with possibly different constants,
for any polynomial density of degree at most two.
\end{lemma}

\begin{proof}
Put $X_\eta=X+\eta$ and $T_\eta=T+\eta$ with $\eta=10^{-65}$.
In the slope coordinate $z=y/x$ we have
\begin{align*}
 H&=x^2(1-bz^2)+x^3(u+vz+z^3)-x^4 F(z),\\
 F(z)&=((z-p)(z-k)-\ell)^2+g^2(z-p)^2,\qquad g,\ell>0,\\
 \widehat D&=C+x(L+Nz)+x^2(X_\eta+Yz+T_\eta z^2).
\end{align*}
Take any point $q$ inside the pocket. Each line through $q$
meets each oval on both sides of $q$. These intersections
exhaust the quartic, so they are simple. On a line $q+r(1,z)$
write $r_m(z)$ for the four roots of $H(q+r(1,z))=h$.
The area Jacobian is $|r|$. For $r_-<0<r_+$ the integral of
$|r|r^j$ from $r_-$ to $r_+$ is $(r_-^{j+2}+r_+^{j+2})/(j+2)$.
Writing $\widehat D(q+r(1,z))=\sum_{j=0}^2 d_j(z)r^j$, we obtain
\[
 I_p(h)+I_o(h)=\int_{\mathbb R}\sum_{j=0}^2 \frac{d_j(z)}{j+2}
           \sum_{m=1}^4 r_m(z)^{j+2}\,dz .
\]
Only the constant term of the quartic depends on $h$. By Newton's
identities the second and third power sums are independent of $h$
and the fourth is affine in $h$. Taking $q=c$ works for the entire
pocket range and proves the lemma.
\end{proof}

\paragraph{Evaluation at the origin.}
Fix $H(c)<h<0$. The integral of the power sums, with all complex
roots counted with multiplicity, is polynomial in $q$ since the leading
coefficient $-F(z)$ is independent of $q$. Integration converges
coefficientwise. Indeed, in unit directions the leading coefficient
is bounded away from zero, and radial rescaling in the slope chart
supplies the factor $(1+z^2)^{-1}$. The polynomial is constant
on the open pocket, hence everywhere. For each fixed $q$ the
four-root sum is affine in $h$, so it agrees with $C_0+C_1h$
at every height, even for nonreal roots. We now take $q=0$.

Put
\[
 W(z,t)=F(z)-t(u+vz+z^3)-t^2(1-bz^2)+ht^4 .
\]
Then $W/F=\prod_m(1-tr_m)$ at $q=0$. Write $[t^n]$ for Taylor
coefficient extraction at zero. For $j=0,1,2$ take
$E_j'(z)=d_j(z)$ and $E_j(0)=0$. The contribution from $j$ is
\begin{align*}
 -\int_{\mathbb R} d_j(z)[t^{j+2}]\log(W/F)\,dz
 &=\int_{\mathbb R} E_j(z)[t^{j+2}]\, W_z/W\,dz\\
 &=-2\pi\,\operatorname{Im}[t^{j+2}]
       \sum_{\operatorname{Im}z_m(t)>0}E_j(z_m(t)),
\end{align*}
where $z_m(t)$ are the roots of $W$ for small real $t$.
Indeed $[t^n]\log(W/F)=O(z^{-n})$ at infinity, so integration by
parts has zero boundary term and the differentiated integrand is
$O(z^{-2})$. Close the contour in the upper half-plane, extract
the coefficient on fixed contours around the upper roots, and take
the real part of the residue formula.

\paragraph{Why the residues suffice.}
For $H(c)<h<0$, take the normalization of the complex projective
closure of $H=h$. Projection from $c$ to the line of slopes
$\mathbb{CP}^1$ is unramified over $\mathbb{RP}^1$, since each
real direction gives four simple real points. The preimage of
the closed upper hemisphere therefore has precisely the two
ovals as boundary. On either oval traversed counterclockwise,
the polar angle about $c$ increases, so the slope follows the
positive boundary orientation of the upper half-plane. Thus both
ovals carry the counterclockwise orientation and their sum is
null-homologous on the compact curve. This is the setting of Gavrilov's residue
argument~\cite[proof of Lemma~1, p.~629]{Gavrilov99}.

Indeed, by Green's theorem the integrals are periods of
$-\sum_j x^{j+1}E_j(y/x)\,dx$. Their sum equals $2\pi i$
times the total residue at the two upper points at infinity.
There $t=1/x$, $z=y/x$ and $W(z,t)=0$. The roots at $t=0$
are simple by Lemma~\ref{lem:milnor}, so $z_m(t)$ is analytic.
The residue of the $j$th term is $[t^{j+2}]E_j(z_m(t))$,
exactly the coefficient above. Height first enters $W$ at order
four, so only the term with $j=2$ can depend on $h$, and then
only affinely.

\paragraph{Rational coefficients.}
Set $A=p+k$, $A_t=A+t/2$ and $V=p^2+\ell$.
The upper roots belong to the factor
\[
 z^2-(A_t+i a(t))z+B(t)+i c(t),
 \qquad (a_0,B_0,c_0)=(g,pk-\ell,pg).
\]
Here subscripts denote Taylor coefficients. At $t=0$ its roots satisfy
$(z-p)(z-k-ig)=\ell$, hence
$\operatorname{Im}z\,(1+\ell/|z-p|^2)=g$. Multiplying the upper
factor by its conjugate gives $W$. The imaginary parts of the upper sums
of $z,z^2/2,z^3/3$ are respectively
\[
 a,\qquad U=A_t a-c,\qquad J=A_tU-Ba-a^3/3 .
\]
Consequently
\begin{equation}
 C_0+C_1h
 =-2\pi\big(Ca_2+La_3+NU_3+X_\eta a_4+YU_4+T_\eta J_4\big).
 \label{eq:affine-upper}
\end{equation}

\pagebreak[3]
Equating coefficients of $z^2,z,1$ in the factorization gives the
following recurrence for $n=1,\dots,4$. Write $\delta_{nj}$ for the
Kronecker symbol and take all sums over $1\le i<n$.
\begin{align*}
 s_n&=-\tfrac12 A\delta_{n1}
       +(\tfrac12 b-\tfrac18)\delta_{n2}
       -\tfrac12\sum_i a_i a_{n-i},\\
 q_n&=\tfrac12 v\delta_{n1}-\tfrac12 B_{n-1}
       -\sum_i a_i c_{n-i},\\
 w_n&=-\tfrac12 u\delta_{n1}-\tfrac12\delta_{n2}
       +\tfrac12 h\delta_{n4}
       -\tfrac12\sum_i(B_i B_{n-i}+c_i c_{n-i}),\\
 a_n&=(w_n+V s_n-pq_n)/(g\ell),\qquad
 B_n=s_n-ga_n,\qquad c_n=k a_n+(q_n-As_n)/g .
\end{align*}

The Taylor coefficients of $a,B,c$ first depend on $h$ at order four.
Differentiating gives $\partial_h a_4=1/(2g\ell)$,
$\partial_h U_4=p\,\partial_h a_4$ and
$\partial_h J_4=V\,\partial_h a_4$. Thus
\[
 C_1=-\frac{\pi}{g\ell}(X_\eta+pY+VT_\eta).
\]

\begin{lemma}[Size of the normalized sum]\label{lem:affine-size}
For the rational field, $\mathcal T(h)=(C_0+C_1h)/(2\pi)$ satisfies
\[
 1.55\cdot10^{-61}<\mathcal T(h)<1.56\cdot10^{-61}
 \qquad (-10^{-3}\le h\le0).
\]
The unshifted numerator satisfies $|X+pY+VT|<3\cdot10^{-82}$.
\end{lemma}
\begin{proof}
The routine in \texttt{affine.py} returns $C_0/\pi$ and
$C_1/\pi$ as exact rationals, using \eqref{eq:affine-upper}
at $h=0$ and the displayed slope. The script \texttt{replay.py} checks
the unshifted bound and both endpoint inequalities. The latter
are also checked in \texttt{Affine.lean}. Linearity between the
endpoints proves the bound for all real heights in the interval.
\end{proof}

%% file: proof/finite.tex
\section{Zeros of the Abelian integrals at bounded heights}\label{sec:finite}

The seven families share one differential system. Its singular
points are the critical values of $H$ in the complex plane. At
the real ones we use local series, allowing logarithms at the
saddles. This reduces the count on $h\ge-8192$ to sign and
monotonicity tests on intervals. The proofs of the estimates
used in those tests are given below.

\subsection*{Why there are nine moments}
By Lemma~\ref{lem:milnor}, the global Milnor number
$\dim_{\mathbb C}\mathbb C[x,y]/(H_x,H_y)$ is nine. This is also
the rank over $\mathbb C[h]$ of the full Petrov module, formed
from polynomial one-forms modulo exact forms and polynomial
multiples of $dH$~\cite{Gavrilov98,Gavrilov99}. We construct
the differential system directly. For background on
Picard--Fuchs systems and monodromy see~\cite{NovikovYakovenko,IlyashenkoYakovenko}.

Let
\[
  m=(1,x,y,x^2,xy,y^2,x^2y,xy^2,x^2y^2)^\top,\quad
  \mathcal X(h)=\frac1{2\pi}\int_{\Omega_h}m\,dx\,dy,\quad \widehat D=d m .
\]
Define $M$ and polynomial pairs $(Q_i,R_i)$ by reducing $Hm_i$,
\[
            Hm_i=(Mm)_i+Q_i H_x+R_i H_y.
\]
Start $(Q_i,R_i)$ at $(xm_i,ym_i)/4$. Subtract their contribution
from $Hm_i$. Euler's identity cancels the highest degree so that
the remainder has degree at most seven. Expand it in the list
\[
 m_j,\qquad x^a y^b H_x\ (a+b\le4,\ b<3),\qquad
 x^a y^b H_y\ (a+b\le4).
\]
The first nine entries give row $i$ of $M$. The others complete
$Q_i,R_i$. To obtain row $i$ of $G$, start with
$(2+\deg m_i)m_i/4$, the divergence of the initial pair. Reduce
the additional divergence, of degree at most three, in the same
list and retain the coefficients of the $m_j$.

\begin{lemma}[Polynomial reductions and spectrum]\label{lem:matrices}
For Table~\ref{tab:parameters}, the 36 polynomials in the list
form a basis in degrees at most seven. Reductions in degrees at
most three need only constant multipliers of $H_x,H_y$.
The resulting $M$ has nine simple eigenvalues. In addition to
the seven real critical values of Lemma~\ref{lem:critical},
they include $u_*\pm i v_*$ with
\[
    492.11138<u_*<492.11139,\qquad
    17.86156<v_*<17.86157 .
\]
\end{lemma}

\emph{Verification.} The script \texttt{obs31.py} inverts the
coefficient matrix over the rationals. Then \texttt{matrices.py}
checks zero and six disjoint sign brackets for the characteristic
polynomial of $M$. The sums of the remaining two roots and of
their squares give the displayed bounds. The files
\texttt{matrices.txt} and \texttt{matrices\_exact.txt} give $M,G$
in the stated order, in rounded and exact form, respectively.

In the quotient by $(H_x,H_y)$, the span of the nine classes
contains 1 and is closed under multiplication by $x,y$ by the
reduction above. They form a basis by the dimension count.
Multiplication by $H$ has matrix $M^\top$ on coefficient columns.
Its minimal polynomial has nine distinct roots, so $H$ generates
the whole algebra, which is isomorphic to $\mathbb C^9$.
Thus the nine critical points $q_i$ are simple, with distinct
values $w_i$. Evaluating the polynomial identities at $q_i$
makes $m(q_i)$ a right eigenvector of $M$ for $w_i=H(q_i)$.

\subsection*{The differential system}
Both gradient components have integral zero over $\Omega_h$
because $H$ is constant on its boundary. Thus $G\mathcal X$
integrates the divergences divided by $2\pi$. Differentiating
the moments with respect to height gives boundary integrals
with weight $\sigma/|\nabla H|$ against arclength. As
$\sigma\nabla H/|\nabla H|$ is the outward normal, the
decomposition of $Hm_i$ and the divergence theorem give
\[
               (h\,\mathrm{Id}-M)\mathcal X'=G\mathcal X .
\]

Take columns $m(q_i)/\sqrt{|\det H''(q_i)|}$ for a matrix $V$,
including this normalization for the two nonreal points.
Order the real eigenvalues increasingly, followed by the
nonreal pair with positive imaginary part first. Set
\[
 Y=V^{-1}\mathcal X,\qquad \mathcal{B}=V^{-1}GV,\qquad D_*=dV,\qquad
 W=\operatorname{diag}(w_i).
\]
Then
$(h\,\mathrm{Id}-W)Y'=\mathcal{B}Y$ and $P=D_*Y$.

\begin{lemma}[Normalization]\label{lem:pfbounds}
For this choice of $V$, the diagonal of $\mathcal{B}$ consists of ones.
In maximum absolute row-sum norm,
$\|\mathcal{B}\|<200$ and $\|D_*\|<16$.
\end{lemma}

\emph{Verification.} The script \texttt{pfbase.py} checks the
exact identities $\operatorname{tr}(M^j(G-\mathrm{Id}))=0$
for $0\le j\le8$. In the eigenbasis these give the diagonal
claim by invertibility of the Vandermonde matrix on the $w_i$.
The script encloses all roots of the characteristic polynomial.
To obtain $m(q_i)$ it takes column nine of
$(w_i\,\mathrm{Id}-M+e_9 e_1^\top)^{-1}$. Invertibility and
$m_1(q_i)=1$ justify this step. The next two entries give $q_i$.
The norm tests in \texttt{pfseries.py} use the resulting
enclosures.

\subsection*{Expansions with uniform error bounds}
Each chart has $h=c+rz,\ |z|\le1$. At an ordinary point choose
$0<|r|\le\tfrac12\min_i|c-w_i|$. With $S=\operatorname{diag}
(r/(c-w_i))$ and $Y=\sum_j a_jz^j$ the recurrence is
\[
        a_{j+1}=S(\mathcal{B}-j\,\mathrm{Id})a_j/(j+1).
\]
At $c=w_i$ take $r>0$ subject to the same restriction omitting $i$,
and set $S_{ii}=0$. Let $R$ be row $i$ of $\mathcal{B}$ with entry $i$ set
to zero. Seek
\[
     Y=\sum_{j\ge0}(a_j+b_j\log|z|)z^j,\qquad b_0=0 .
\]
The entries of $a_0$ off row $i$ and $(a_1)_i$ are free.
Set $(a_0)_i=-Ra_0$, take $a_1=S\mathcal{B}a_0$ off row $i$ and
$b_1=e_iRa_1$. For $j\ge1$ compute rows other than $i$ by
\begin{align*}
 b_{j+1}&=S(\mathcal{B}-j\,\mathrm{Id})b_j/(j+1),\\
 a_{j+1}&=\big(S(\mathcal{B}-j\,\mathrm{Id})a_j-Sb_j-b_{j+1}\big)/(j+1).
\end{align*}
Then set
\[
 (b_{j+1})_i=Rb_{j+1}/j,\qquad
 (a_{j+1})_i=\big(Ra_{j+1}-(b_{j+1})_i\big)/j .
\]
Direct substitution proves these identities. The nine independent
choices of free entries give a fundamental matrix on each side,
by uniqueness of the constant and linear asymptotic coefficients.
For a disk collapsing at an extremum $q_i$, all free entries
are zero except $(a_1)_i=\sigma r$. Indeed the area is
$2\pi|h-c|/\sqrt{|\det H''(q_i)|}+o(|h-c|)$ by the quadratic
approximation at the extremum. Such a disk has no logarithmic term.

For $j\ge500$ the greater of $\|a_j\|,\|b_j\|$ contracts by a
factor at most $3/4$ per step. Off row $i$, the bound for $b_{j+1}$
is $(j+200)/(2(j+1))<0.7$ times the preceding maximum, and the
extra terms in $a_{j+1}$ cost less than $1.2/(j+1)$ times it.
Restoring row $i$ costs at most $200/j$ times the corresponding
off-row bound, plus $|(b_{j+1})_i|/j$ in the analytic part, with
row sums understood for matrix solutions. The regular recurrence
has the same contraction. This proves convergence, including
termwise differentiation away from the pole.

If truncation ends at $n\ge500$ with the two norms bounded by $t$,
the vector or matrix error at $z=\pm1$ is bounded by $4t$.
For a combination with coefficient vector $u$ the scalar error,
both in value and in the $z$-derivative of the omitted tail on
$|z|\le1$, is bounded by
\[
                      10^4(n+3)^2t\|u\|.
\]
Indeed for $j\ge2$ both $|z|^{j-1}$ and
$|z|^{j-1}|\log|z||$ are at most one, with the latter extended
by continuity at zero. Summing $16(2j+1)t(3/4)^{j-n}\|u\|$
for $j>n$ suffices. Since $h=c+rz$, divide the derivative
enclosure by $r$ and its error bound by $|r|$ to obtain a bound
for $P'(h)$. The script \texttt{pfseries.py} uses these
errors for an entire basis or a selected solution. It inverts
the enclosed basis at $z=\pm1$ to match neighboring charts.
Each ordinary step ends at the next center. The code checks
the direction of travel and ends the last step at the adjacent
critical chart boundary or the cutoff.

\subsection*{Continuation at critical heights}
On a regular contour the flow of $\nabla H/|\nabla H|^2$ is
analytic in height, uniformly for small height changes by
compactness. Green's theorem writes each disk moment as a
boundary integral, hence it is analytic even if another component
is critical. This justifies setting its logarithm coefficients to
zero. At a saddle, the moments of the \emph{whole superlevel
set} match with the same analytic and logarithmic series on both
sides. Here is a justification of the matching of the free entries.

In a Morse chart $H=c+uv$ take a small square $|u|,|v|\le l$ and
denote the density including the Jacobian by $f(u,v)$. At height
$c+s$ the negative derivative of the local superlevel integral is
\[
       \int_{|s|/l}^l
       \big(f(u,s/u)+f(-u,-s/u)\big)\,\frac{du}{u}.
\]
Split at $\sqrt{|s|}$ and substitute $|s|/u$ on the lower half.
After subtracting $2f(0,0)\log(l^2/|s|)$ the limit is
\[
 \int_0^l \big(f(u,0)+f(-u,0)+f(0,u)+f(0,-u)-4f(0,0)\big)
          \,\frac{du}{u}.
\]
If the first derivatives are bounded by $K$, each replacement
by an axis value costs at most
$K|s|\int_{\sqrt{|s|}}^l u^{-2}\,du\le K\sqrt{|s|}$.

The contributions outside the square are smooth near $s=0$ by
transversality at its sides. The moments are continuous at $s=0$,
and the logarithmic coefficient and the regular part of their
derivative have the same limits from both sides. This determines
the same $a_0,b_1,a_1$ for the transformed superlevel vector,
hence the same series by the recurrence.

Let $Y_p$ be the solution from the minimum for the pocket.
The normalized outer integral equals $\mathcal T-D_*Y_p$
between $H(c)$ and zero. Below $H(c)$ the same formula holds
by analytic continuation, since the pocket solution is analytic
at collapse and the outer oval is regular there.

At $A$ continue $Y_p$ by retaining exactly the same coefficients
$a_j,b_j$ on the positive side. Just below zero the normalized
superlevel integral is $\mathcal T-2D_*Y_p$. Its scalar expansion
$f(z)+g(z)\log|z|$ determines $f,g$ uniquely there. Indeed in
a vanishing combination, division by the lowest nonzero Taylor
power would leave a nonzero constant or a divergent logarithm.
The superlevel matching therefore gives
\[
        P_{\rm merged}(h)=\mathcal T(h)-2D_*Y_p(h),
               \qquad 0<h<H(B).
\]
It gives equality first near $0^+$. Both sides are real-analytic
on the whole open interval, the right side by the differential
system, so equality holds throughout. Beyond the loop $Y_p$ no
longer represents a pocket disk.

From the two highest maxima descend independently to saddle $C$.
Their sum continues across $C$ to give the disk containing both
high maxima, called the cap. Follow it through the height of the
low maximum and down to $B$. The low disk starts at its own
maximum and is followed down to $B$ as well. This covers every
family in Section~\ref{sec:rationalcritical}.

\begin{lemma}[Two continuations to $B$]\label{lem:checkB}
At $H(B)$ the enclosures from \texttt{finite.py} for
$P_{\rm merged}$ and $P_{\rm cap}+P_{\rm low}$ overlap.
Their difference in absolute value is bounded by $10^{-160}$.
The common value lies in $(7.13699,7.13700)\,10^{-20}$.
\end{lemma}
Equality follows geometrically by splitting the superlevel disk.
The numerical comparison tests the entire continuation from
the minimum through $A$ against that from the maxima through
$C$. The two limiting lobe integrals are about $-0.03098$
and $+0.03098$.

\subsection*{Interval tests and outputs}
After reflection if needed, each half-chart has $0\le z\le1$ and
the representation $f(z)+g(z)\log z$ with polynomial $f,g$,
$g(0)=0$, and the uniform errors above. The script \texttt{count.py}
subdivides until an interval has a strict sign or an enclosed
derivative of strict sign. In the latter case it tests both
endpoint values. Opposite signs yield a unique root, enclosed
by bisection and a final test on rational endpoints. At zero it
uses $|z\log z|\le-w\log w$ on $[0,w]$ for $w<0.35$.

For tighter bounds on $[v-u,v+u]$ write $z=v+u\tau$,
$|\tau|\le1$. The script shifts the terms of degree below 36
and bounds the rest as $z^{36}$ times a polynomial on the original
interval, also using the product rule for its derivative. For
$u/v<0.68$ it expands $\log(v+u\tau)$ through degree 50. Both
the omitted logarithm and its $\tau$-derivative are bounded by
$(u/v)^{51}/(1-u/v)$. The arithmetic includes all product errors.
Only the choice of steps and proposed integer endpoints may rely
on approximate values. All acceptance inequalities use enclosures.

\clearpage
\subsection*{Certified bounds for the fixed field}
The next three lemmas concern Table~\ref{tab:parameters} with
the shift $\eta$ and heights $h\ge-8192$. The driver
\texttt{finite.py} visits every family as described above.
The strict comparisons in \texttt{count.py} include truncation
and rounding errors. Derivative signs refer to increasing $h$.

\begin{lemma}[Isolating intervals]\label{lem:bands}
For each row $(i,s)$ of Table~\ref{tab:intervals} let
\[
             [l,u]=[i-2,i+3]\,10^{-51}.
\]
On the indicated family $sP(l)<-10^{-114}$ and $sP(u)>10^{-114}$.
On $[l-2\cdot10^{-51},u+2\cdot10^{-51}]$, $sP'>10^{-105}$.
The 29 intervals lie in $(-7000,500)$, farther than
$9\cdot10^{-41}$ from any real critical height. Intervals
on the same family are separated by at least $10^{-51}$.
In increasing order, the last nine pocket intervals are
within $1.1\cdot10^{-28}$ of $-2^{-j}$ for $j=25,\ldots,33$.
Matching the ten pocket intervals to the last ten outer ones
in order gives opposite derivative signs and
$|h_o-h_p|<6\cdot10^{-9}|h_p|$ for every choice of
heights in the two matched intervals. At either endpoint
of the two intervals near $-2^{-31}$,
$10^{-94}<|P|<3\cdot10^{-94}$.
\end{lemma}

\emph{Verification.} The endpoint, derivative and separation
tests are in \texttt{count.py}. The script \texttt{replay.py}
checks the pair and target bounds on the rational endpoints.

\begin{lemma}[Exclusion]\label{lem:exclusion}
On each family, outside its open isolating intervals,
$|P|>10^{-114}$ except within $10^{-81}$ in height of the
collapse of that disk. The bound holds on all three incident
branches at each saddle, including their limiting values.
\end{lemma}

\emph{Verification.} The subdivision in \texttt{count.py}
accepts a subinterval with a direct lower bound on $|P|$ or
uses a strict derivative sign and the bounds at both ends.
When isolating a zero it applies the same monotonicity on
both sides of the bracket.

\begin{lemma}[Collapse]\label{lem:collapsing}
Within $10^{-81}$ in height of a disk's own collapse,
$|P'|>10^{-25}$. The only zero there is the collapse itself.
\end{lemma}

\emph{Verification.} The extremum series has zero constant term.
The initial test in \texttt{count.py} bounds its derivative on
twice the stated range.

\begin{proposition}[Finite zero count]\label{prop:pressure}
For regular ovals at $h\ge-8192$ the Abelian integral has
12 outer, 10 pocket, 5 merged and 2 cap zeros, all simple.
There are none on the three single-maximum families.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:bands} gives one simple crossing per row.
Lemmas~\ref{lem:exclusion} and~\ref{lem:collapsing} exhaust the
remaining ovals. A disk collapsed to a point is excluded.
\end{proof}

\clearpage
\begin{center}
\refstepcounter{table}\label{tab:intervals}
{\color{ink}\textbf{Table \thetable.} Isolating intervals for the
29 finite zeros and stability for $\epsilon>0$.}\par\medskip
\small\renewcommand{\arraystretch}{1.40}
\input{proof/brackets}
\end{center}

\paragraph{Reading Table~\ref{tab:intervals}.}
Join the digit groups in each row to form the signed integer $i$.
The height bracket is $[i-2,i+3]\,10^{-51}$ and $s$ is the
sign of $P'$ on it. For example, the eighth pocket row lies
near $-2^{-31}$. There $s=+1$ and $\sigma=+1$, so the cycle
repels for $\epsilon>0$. Its outer partner has $s=-1$ and
$\sigma=-1$ and also repels. Although nearly equal in height,
these ovals belong to different annuli. Section~\ref{sec:exhaustflow}
shows why the full height range of each orbit stays in its bracket
and why the sign of $\epsilon\sigma s$ determines stability.

%% file: proof/brackets.tex
\begin{tabular}{@{}lrcl@{}}\toprule
Family & Integer $i$ & $s$ & Stability \\
\midrule
Pocket & \texttt{-171507\,7215999842\,2453062079\,9222999511\,2584101171} & \(-1\) & Attracting \\
 & \texttt{-2980\,2322387695\,3125000000\,0546069102\,9369270373} & \(+1\) & Repelling \\
 & \texttt{-1490\,1161193847\,6562499998\,4188061167\,5445095301} & \(-1\) & Attracting \\
 & \texttt{-745\,0580596923\,8281250018\,6996462013\,2642409683} & \(+1\) & Repelling \\
 & \texttt{-372\,5290298461\,9140624882\,9216012635\,8968031916} & \(-1\) & Attracting \\
 & \texttt{-186\,2645149230\,9570312922\,2788247435\,0576733192} & \(+1\) & Repelling \\
 & \texttt{-93\,1322574615\,4785155354\,5566527124\,7935414137} & \(-1\) & Attracting \\
 & \texttt{-46\,5661287307\,7392579212\,9841829394\,4625975134} & \(+1\) & Repelling \\
 & \texttt{-23\,2830643653\,8696288370\,6142408527\,7242772877} & \(-1\) & Attracting \\
 & \texttt{-11\,6415321826\,9348144707\,5584993968\,5439252655} & \(+1\) & Repelling \\
\midrule
Outer & \texttt{-1\,8495943915\,3503996724\,8308631367\,5287718248\,4068319176} & \(+1\) & Attracting \\
 & \texttt{-10495850\,8982040233\,1728234036\,5440576370\,6279929474} & \(-1\) & Repelling \\
 & \texttt{-171507\,7215999842\,2453062096\,8354665999\,3192295187} & \(+1\) & Attracting \\
 & \texttt{-2980\,2322387695\,2115346208\,8434931885\,1635384165} & \(-1\) & Repelling \\
 & \texttt{-1490\,1161193850\,5793728609\,2439329109\,9169058454} & \(+1\) & Attracting \\
 & \texttt{-745\,0580596889\,2609513602\,9520947839\,4627015451} & \(-1\) & Repelling \\
 & \texttt{-372\,5290298678\,3311385924\,3043066641\,9321063111} & \(+1\) & Attracting \\
 & \texttt{-186\,2645148450\,3972129109\,1900817527\,6491425904} & \(-1\) & Repelling \\
 & \texttt{-93\,1322576270\,6426507655\,5944492424\,0912561182} & \(+1\) & Attracting \\
 & \texttt{-46\,5661285296\,6860086067\,7048991748\,1019466466} & \(-1\) & Repelling \\
 & \texttt{-23\,2830644932\,7631822217\,5741872320\,1226952533} & \(+1\) & Attracting \\
 & \texttt{-11\,6415321501\,0435200238\,0555521476\,7870661157} & \(-1\) & Repelling \\
\midrule
Merged & \texttt{6\,0945493471\,2466930515\,3281796889\,0083595872} & \(+1\) & Attracting \\
 & \texttt{68\,9497020980\,6776696709\,7489587716\,3227277034} & \(-1\) & Repelling \\
 & \texttt{460\,5652277268\,3506522811\,5899661277\,7414857180} & \(+1\) & Attracting \\
 & \texttt{4127\,5129538220\,2570910566\,7623117262\,7272424770} & \(-1\) & Repelling \\
 & \texttt{319087\,8319766473\,0148873845\,5366723366\,4734130444} & \(+1\) & Attracting \\
\midrule
Cap & \texttt{251\,8811002522\,1070627703\,9669845339\,9992947638\,0712039674} & \(+1\) & Attracting \\
 & \texttt{629\,9398426816\,4937797979\,2223246900\,8650025486\,3955191285} & \(-1\) & Repelling \\
\bottomrule\end{tabular}

%% file: proof/finiteflow.tex
\section{From Abelian integrals to an exact count at finite heights}
\label{sec:exhaustflow}

\begin{proposition}[Finite orbits]\label{prop:finite}
Let $0<|\epsilon|\le10^{-1000}$. Each of the 29 annuli swept
out by the ovals over the intervals in Table~\ref{tab:intervals} contains
exactly one periodic orbit of $W_\epsilon$. Its entire height
range lies strictly inside the corresponding interval. These
hyperbolic orbits exhaust the periodic orbits in $\{H\ge-8192\}$.
\end{proposition}

The main difficulty is to exclude additional periodic orbits,
including ones that spend a long time near a saddle. We use two
facts about any such orbit. The integral of $\widehat D$ over
its interior vanishes exactly, and its variation in height is
controlled by its length. A length bound independent of the
period will let us compare the interior with a disk bounded by
a regular Hamiltonian oval, even when the range of heights
contains a saddle value.

The proof is a deduction from the geometric bounds of
Section~\ref{sec:rationalcritical} and the estimates on the
Abelian integral in Lemmas~\ref{lem:bands} and~\ref{lem:exclusion}.
Since $I=2\pi P$, lower bounds on $|P|,|P'|$ also hold for
$|I|,|I'|$.

\subsection*{From line crossings to height variation}
\begin{lemma}[Length of a periodic orbit]\label{lem:orbitlength}
Let $\gamma\subset[-R,R]^2$ be a periodic orbit of a planar
polynomial vector field of degree at most $d$, traversed once.
A line transverse to $\gamma$ meets it at most $d+1$ times.
The total variation of each coordinate is at most $2R(d+1)$,
and the length of $\gamma$ is at most $4R(d+1)$.
\end{lemma}

\begin{proof}
The orbit is simple by uniqueness of solutions.
Along the line, consecutive crossings alternate between entering
and leaving the disk bounded by $\gamma$. Since the orbit has
a fixed orientation, its velocity normal to the line alternates
in sign. Between consecutive crossings there must therefore be
a point where the field is tangent to the line or vanishes. Its normal component
restricted to the line is a polynomial of degree at most $d$,
nonzero at each crossing. This proves the first claim.
By Sard's theorem almost every vertical line is transverse.
The one-dimensional coarea formula gives
\[
 \operatorname{Var}_\gamma(x)
 =\int_{-R}^R \#\big(\gamma\cap\{x=t\}\big)\,dt\le 2R(d+1).
\]
Horizontal lines give the bound for $y$. Adding the two bounds
gives the length estimate.
\end{proof}

The contact argument is classical (see Bam\'on~\cite{Bamon}),
as is the use of line intersections to measure length
(see Santal\'o~\cite{Santalo}). Our use of the two together
extends to a field $(-H_y,H_x)+\epsilon E$ of any degree~$d$.
Along an orbit, $dH=\epsilon(E_1\,dy-E_2\,dx)$, so the total
variation of $H$ is at most $4R(d+1)|\epsilon|\sup_\gamma |E|$.
No bound on the time of a circuit is needed.

For the present field take $R=10^7$. Lemma~\ref{lem:quartic}
gives $H(z)\le-10^{-5}r^4+40r^3+30r^2$ for $r=|z|_\infty$.
Thus $\{H\ge-8193\}$ lies inside the box. Bounding each
monomial there gives
\[
 |B|<10^{24},\qquad
 |\widehat D|,\ |\nabla\widehat D|,\ |\nabla B|,\ \|H''\|<10^{18}.
\]
Let $\gamma\subset\{H\ge-8192\}$ be a periodic orbit and write
$\Omega$ for its bounded disk. The identities
\[
 dH=\epsilon B\,dy\quad\text{on }\gamma,\qquad
 \int_\Omega\widehat D\,dx\,dy=0
\]
follow from the equation of motion and the divergence theorem.

With $[a,b]=H(\gamma)$, Lemma~\ref{lem:orbitlength} gives
\[
 \operatorname{length}(\gamma)\le16R,\qquad
 b-a\le|\epsilon|\sup_\gamma|B|\,\operatorname{Var}_\gamma(y)
       <q=10^{-960}.
\]
To compare $\Omega$ with an oval's disk, we bound the integral
of $|\widehat D|$ over an entire strip $|H-h|\le w$.
For fixed $x$ the polynomial
$H(x,y)-h$ has leading coefficient $-1$ in $y$. Factoring it over
$\mathbb C$ shows that any such $y$ is within $w^{1/4}$ of at least
one of its four roots. The total length on the vertical line is
at most $8w^{1/4}$. Hence for $w\le10^{-600}$,
\begin{equation}\label{eq:thinpressure}
 \int_{\{|z|_\infty\le R,\ |H-h|\le w\}}|\widehat D|\,dx\,dy
 \le16R\,10^{18}w^{1/4}<10^{-122}.
\end{equation}
We choose $w=10^{-600}$ so that $w>3q$ and the strip error
is below the exclusion threshold $10^{-114}$ for $|I|$.

\subsection*{Equilibria and collapsing disks}
We need to know which strips can contain equilibria of
$W_\epsilon$. By Lemma~\ref{lem:critical}, every critical
point $z_i$ of $H$ satisfies $|z_i|_\infty<24$, and the
least singular value of $H''(z_i)$ exceeds $0.05$.
On each unit disk about $z_i$ termwise differentiation gives
$\|H''\|,\|H'''\|<10^7$ and $|\nabla\widehat D|<10^4$.

At an equilibrium $z$ in the box, $|\nabla H|=|\epsilon B|<10^{-976}$.
Lemma~\ref{lem:gradient} places $z$ within $10^{-50}$ of
some $z_i$. Taylor expansion there gives
$|\nabla H(z)|\ge0.04|z-z_i|$. Thus the equilibrium is within
$10^{-974}$ of $z_i$ and its height differs from $H(z_i)$ by
less than $10^{-1940}$. Along the segment joining it to $z_i$
the same height bound holds. Its linearization differs by less
than $0.01$ in operator norm from a quarter-turn times $H''(z_i)$.
It is therefore nondegenerate and has the same index as $z_i$.

On the circle of radius $10^{-35}$ about an extremum $z_i$,
Taylor expansion and definiteness give $|H-H(z_i)|>10^{-72}$.
The component of $|H-H(z_i)|\le2\cdot10^{-81}$ containing $z_i$
is therefore confined to this circle's disk. There
$\widehat D$ has constant strict sign since
$|\widehat D(z_i)|>10^{-24}$ by Lemma~\ref{lem:critical}.
The zero integral over $\Omega$
excludes any periodic orbit in this component. In particular,
an orbit meeting a collapsing oval within $10^{-81}$ of its
extreme height is excluded by the oscillation bound. A regular
family passing through the same height elsewhere is unaffected.

\subsection*{Exclusion at the saddles}
\begin{lemma}[Topology of a saddle strip]\label{lem:saddlestrip}
Let $h_i$ be a saddle height and $w>0$ such that
$[h_i-w,h_i+w]$ contains no other critical height. The component
of $|H-h_i|\le w$ containing the saddle is a pair of pants
(a closed disk with two open disks removed). The outer boundary
is at $h_i-w$. At $A$ the two holes are bounded by the pocket
oval at $h_i-w$ and the merged oval at $h_i+w$. At $B$ and
$C$ both holes are bounded by ovals at $h_i+w$. Any other
component is an annulus of regular ovals.
\end{lemma}

\begin{proof}
Remove the open superlevel set $\{H>h_i+w\}$ from $\{H\ge h_i-w\}$.
By Section~\ref{sec:rationalcritical}, at $A$ this removes a
disk from the interior of an annulus. At $B,C$ it removes two
disks from the interior of one disk. On any component without
a critical point, the flow of $Z=\nabla H/|\nabla H|^2$ increases
height at unit speed. By compactness it identifies the component
with a circle times the height interval.
\end{proof}

If $[a-2q,b+2q]$ meets a critical height $h_i=H(z_i)$, then
$|H-h_i|<3q$ on $\gamma$. Consider the strip with $w=10^{-600}$.
By Lemma~\ref{lem:critical}, distinct critical heights differ by
more than $10^{-5}$. The segment bound for equilibria therefore
puts every equilibrium in this strip in the component containing
$z_i$. If $z_i$ is an extremum, we already excluded orbits
in that component.

Suppose $z_i$ is a saddle and $\gamma$ lies in its component.
By Lemma~\ref{lem:saddlestrip}, there are only two holes to
consider. If $\Omega$ contains neither, it lies entirely in
the component. Yet the index of the field along a periodic
orbit is $+1$, and each equilibrium here has index $-1$.
If $\Omega$ contains one hole, compare it with the disk
bounded by that hole's oval. If it contains both, use the
disk bounded by the outer oval. In either case the disks agree
outside the strip. By \eqref{eq:thinpressure} their integrals
of $\widehat D$ differ by less than $10^{-122}$. This is
impossible since the integral over $\Omega$ vanishes and
Lemma~\ref{lem:exclusion} gives $|I|>10^{-114}$ on all three
boundary ovals.

\subsection*{Location in a regular annulus}
If $[a-2q,b+2q]$ misses the critical heights,
use the component of $a-q\le H\le b+q$ containing $\gamma$.
It is an annulus of regular ovals, free of equilibria by the
height bound on their locations. If the wider range meets a
critical height, the remaining possibility from the preceding
analysis is a strip component disjoint from the critical point.
It too has no equilibria. In both cases the annulus structure
follows from the flow of $Z$ as in Lemma~\ref{lem:saddlestrip}.

The index $+1$ forces $\Omega$ to contain the hole of this
annulus. For every $h\in[a,b]$, $\Omega$ agrees off the annulus
with the disk of the corresponding oval. Their symmetric difference
lies in $|H-a|\le2q$ in the first case, or in
$|H-h_i|\le10^{-600}$ in the second. By
\eqref{eq:thinpressure}, $|I(h)|<10^{-122}$. The collapsing
disks have already been excluded. By Lemma~\ref{lem:exclusion}
every $h\in[a,b]$ therefore lies in an open isolating interval.
Since the intervals of one family are disjoint, $[a,b]$ lies
wholly in one of them.

\subsection*{Hyperbolicity}
We now compare the time integral of $\widehat D$ on $\gamma$
with $\sigma I'(h)$ on a nearby oval. This determines the
stability of any orbit in the interval.
Fix $h\in[a,b]$ and parametrize its oval $z(s)$ by arclength.
Its length $d$ is at most $16R$ by Lemma~\ref{lem:orbitlength}
applied to $W_0$. In the tube of heights
$[h-q,h+q]$, we have $|\nabla H|>10^{-100}$ by
Lemma~\ref{lem:gradient} and the separation from critical heights.
There $|Z|<10^{100}$ and $\|Z'\|<10^{219}$. Its flow $\Phi_t$
satisfies, for $|t|\le q$,
\[
 |\Phi_t(z)-z|\le10^{-860},\qquad
 \|D\Phi_t(z)-\mathrm{Id}\|\le e^{10^{219}q}-1<10^{-740}.
\]
The orbit is transverse to the fibers of this tube, since the
component of $W_\epsilon$ in the Hamiltonian direction has magnitude
at least $|\nabla H|-|\epsilon B|>0$. Its projection to the oval is
a covering of degree one in absolute value, since a simple closed
curve surrounding the hole of an annulus winds around it just once.
Thus write it as $\widetilde z(s)=\Phi_{t(s)}(z(s))$.
The identity $dH=\epsilon B\,dy$ gives
$|t'|\le10^{-976}|\widetilde z'|$. The chain rule now yields
$|\widetilde z'|<2$ and $|\widetilde z'-z'|<10^{-739}$.

In particular, the two speeds $|W_\epsilon(\widetilde z)|$ and
$|\nabla H(z)|$ differ by less than $10^{-841}$, and their
reciprocals differ by less than $10^{-640}$. The density values
at the two points differ by at most $10^{-842}$. Using $d<10^9$
and the box bounds gives
\[
 \left|\int_0^d
 \frac{\widehat D(\widetilde z)|\widetilde z'|}{|W_\epsilon(\widetilde z)|}
 \,ds-\int_0^d\frac{\widehat D(z)}{|\nabla H(z)|}\,ds\right|
 <10^{-600}.
\]
The second integral is $\sigma I'(h)$ by motion of the disk
boundary. The first, multiplied by $\epsilon$, is the logarithm
of the nontrivial Floquet multiplier by the divergence formula.
Lemma~\ref{lem:bands} gives $|I'|>10^{-105}$ on the interval,
so the sign of this logarithm is the sign of $\epsilon\sigma I'(h)$.
All periodic orbits in the interval are thus hyperbolic with
the same stability.

\clearpage
\subsection*{At most one orbit per interval}
The stability rule just proved gives uniqueness without a bound
on the derivative of a return map between candidate cycles.
Two such orbits in one interval would be nested. Neither
complementary component of the family annulus could lie between
them, since both curves separate its two boundaries. Thus the
annulus between them lies wholly in the same interval and has
no equilibria. Reverse time if
necessary to make both attracting. In this closed annulus the
relative boundary of the basin of the inner orbit is nonempty,
compact, invariant and disjoint from both orbits. By the
Poincar\'e--Bendixson theorem it contains a periodic orbit.
This orbit must also be attracting. Its open basin is disjoint
from that of the inner orbit. It cannot even meet the boundary
of the latter basin, which is a contradiction.

\subsection*{Trapping an orbit between two deformed ovals}
For existence, we deform the two endpoint ovals so that the
field crosses each everywhere in one direction. The deformation
cancels the variation in normal velocity to first order,
leaving its mean $\epsilon I/d$.
For either oval write $z(s)$ in counterclockwise arclength and
put $E=(B,0)$. Use the height tube just estimated, with
$|t|\le q$. Define $v$ by
\[
 v(0)=0,\qquad v'(s)=\det(E(z(s)),z'(s))-I/d .
\]
It is periodic by the divergence theorem, with
$|v'|\le2\cdot10^{24}$. Since $d<10^9$, $|\epsilon v|<q$.
Deform the oval to $\bar z(s)=\Phi_{\epsilon v(s)}(z(s))$.
Height and flow uniqueness make this graph simple, preserving
orientation. By the same chain rule and flow bounds,
$|\bar z-z|\le10^{-860}$ and $|\bar z'-z'|<10^{-739}$.
Using $H(\bar z)=h+\epsilon v$ gives
\[
 \epsilon^{-1}\det(W_\epsilon(\bar z),\bar z')
  = I/d+\det(E(\bar z),\bar z')-\det(E(z),z').
\]
The last two terms together have magnitude less than $10^{-710}$,
whereas $|I|/d>10^{-123}$. The normal velocity out of the disk
therefore has the sign of $\epsilon I$ everywhere.

The endpoint ovals differ in height by $5\cdot10^{-51}$.
As each deformation changes the height by less than $q$,
the two graphs remain strictly ordered. They lie in the
annulus for the same family extended by $q$ at both ends.
This annulus avoids
equilibria by the critical-height and equilibrium bounds.
The opposite signs make the closed annulus between the two
deformed ovals positively invariant after a possible reversal
of time. The Poincar\'e--Bendixson theorem gives a periodic
orbit there. The location result puts it strictly in the original
interval since all other intervals of that family are at least
one grid step away. This proves Proposition~\ref{prop:finite}.\hfill$\square$

%% file: proof/infinity.tex
\section{Exact count near infinity}\label{sec:exhaustfar}
\begin{proposition}[Exterior orbit]\label{prop:far}
For \(0<|\epsilon|\le10^{-1000}\) exactly one periodic orbit
of \(W_\epsilon\) meets \(\{H\le-7000\}\).
It is hyperbolic, repelling for \(\epsilon>0\) and attracting for
\(\epsilon<0\). At its intersection with the
positive horizontal axis, \(-H\) belongs to
\[
 \bigl(7.04358533845962251,\ 7.04358533845962252\bigr)\,10^{121}.
 \tag{F1}\label{farbracket}
\]
\end{proposition}

The exterior disk integral of \(\widehat D\) has exactly one zero
for \(h\le-7000\). We first isolate this simple zero with
\(-h\) in \eqref{farbracket}. We then compare the integral to a
return map and exclude orbits that make excursions into this region.

\subsection*{A convergent expansion}
Use the signed direction charts
\((x,y)=r(\alpha,\beta)\) with \((\alpha,\beta)=(1,v),(v,1)\),
\(-1\le v\le1\). Write \(\langle\cdot\rangle\) for the sum of
the two integrals in \(v\), and put
\[
 H=Vr^2+Ur^3-Fr^4,\qquad \widehat D=C+A_1r+A_2r^2.
\]
Here \(A_2\) includes the shift \(10^{-65}(\alpha^2+\beta^2)\).

\begin{lemma}[Bounds on rays]\label{lem:rays}
For the field of Table~\ref{tab:parameters} and every direction
in both signed charts,

\[
 \begin{gathered}
  0.002<F<16,\quad |U|<20F^{3/4},\quad |V|<2,\quad
  |A_1|,|C|<1,\quad |A_2|<3,\quad 9U^2+32VF>0,\\
  \left|r_{\pm}^2(2V+U r_\pm)/4\right|<512,\qquad
  r_\pm=\frac{3U\pm\sqrt{9U^2+32VF}}{8F}.
 \end{gathered}
\]
\end{lemma}
\emph{Verification.} The script \texttt{infinity.py} uses
outward-rounded interval bounds. It bisects the slope interval
wherever any comparison fails, covering both charts on
236 accepted panels.

The derivative of the radial quartic vanishes only at
\(0,r_+,r_-\), and the last bounds contain its values at \(r_\pm\).
Thus all its critical values, even over complex \(r\), are real
with modulus less than 512. In particular, for \(R\ge512\),
\(H\ge-R\) cuts each signed line in a single interval containing
zero, with two simple real endpoints.

Set \(s=R^{-1/4}\), \(t=\sqrt{512}\,s^2\), and \(q=sr\). The equation
\[
 F q^4-U s q^3-V s^2 q^2=1
 \tag{F2}\label{farradius}
\]
has four holomorphic root branches on a neighborhood of
\(|s|\le512^{-1/4}\). Indeed the roots are distinct at zero
and any collision for \(s\ne0\) would give a radial critical
value \(-s^{-4}\). The simple local branches extend by continuation
on the disk. For \(z=F^{1/4}q\) the usual polynomial root bound
gives
\[
 |z|\le1+\max(1,20|s|,45|s|^2)<6,\qquad |q|<30 .
\]
The exterior disk integral \(I(h)\), scaled to
\(J(t)=s^4 I(-s^{-4})\), is the chart integral of
\[
 Cs^2q^2/2+A_1sq^3/3+A_2q^4/4
\]
summed over the two branches starting at \(\pm F^{-1/4}\).
This uses the Jacobian \(|r|\). Replacement of \(s\) by \(-s\)
exchanges the branches with \(q\) negated. Consequently \(J\)
is holomorphic for \(|t|\le1\), with \(|J|<10^7\) there by the
displayed uniform bounds.

Write \(J(t)=\sum_{m\ge0} c_m t^m\). Replacement of \(s\) by \(is\)
selects the remaining two radial roots at the same height.
Newton's identities for the primitive summed over all four roots
give the even part of \(J\). With \(d=U/F,\ e=V/F\), it is
\(c_0+c_2t^2\), where
\[
 \begin{aligned}
 c_0&=\langle A_2/(2F)\rangle,\\
 c_2&=\frac{1}{1024}\left\langle
 C(d^2+2e)/2+A_1d(d^2+3e)/3+A_2(d^4+4ed^2+2e^2)/4
 \right\rangle .
 \end{aligned}
\]
Equivalently, the four-root sum from Section~\ref{sec:affine-trace}
gives \(2(c_0+c_2 t^2)=s^4(C_0+C_1h)\) at \(h=-s^{-4}\).
Thus \(c_0=-C_1/2\) and \(c_2=C_0/1024\).

For odd \(m=2j+1\) put \(n=4j-2\) and
\(b_k=[w^k](F-Uw-Vw^2)^{n/4}\), taking the positive branch
at zero. Then
\[
 c_m=\frac{-2}{n\,512^{m/2}}
 \left\langle C b_{n+2}+A_1 b_{n+3}+A_2 b_{n+4}\right\rangle .
 \tag{F3}\label{farodd}
\]
To see this, put \(w=1/r\) on the positive branch, so
\(w=s\varphi(w)\), \(\varphi(w)=(F-Uw-Vw^2)^{1/4}\).
For any Laurent polynomial \(p\) and any nonzero integer \(n\),
\([s^n]p(w(s))=[w^{n-1}]p'(w)\varphi(w)^n/n\) by
differentiation and change of variable in a residue.
Apply this to \(p=Cw^{-2}/2+A_1w^{-3}/3+A_2w^{-4}/4\).
The two roots contribute equally to even powers in \(s\),
giving \eqref{farodd} also for \(n=-2\).
The coefficient recurrence used in the script is
\[
 (k+1)b_{k+1}=(k-n/4)d b_k+(k-1-n/2)e b_{k-1},\quad
 b_{-1}=0,\quad b_0=F^{n/4}.
\]

\subsection*{Bounds for the scaled disk integral}
\begin{lemma}[Exterior coefficients and signs]\label{lem:exterior}
For Table~\ref{tab:parameters} with the shift $\eta$,
$c_0>10^{-63}$ and
\[
 -0.001<J'(t)<-0.00020\qquad(0\le t\le9/32).
 \tag{F4}\label{farderiv}
\]
As $R$ runs through the two endpoints in~\eqref{farbracket},
$J(\sqrt{512/R})$ is first negative and then positive, with
both absolute values exceeding $10^{-84}$. At $m=0,2$
the enclosures from angular integration and the affine
formulas overlap and differ by less than $10^{-87}$.
\end{lemma}

\emph{Verification.} The script \texttt{infinity.py} uses complex
ball integration for $c_0,c_2$ and the odd coefficients through
$m=23$. For holomorphic enclosures the square root of $F$
rejects balls meeting its branch cut. For $u=9/32$ the
deviation of $J'$ from $c_1$ is bounded by
\[
 \sum_{m=2}^{23}m|c_m|u^{m-1}+
 10^7u^{23}\left(\frac{24}{1-u}+\frac{u}{(1-u)^2}\right)
\]
by Cauchy's estimate. The finite sum and the tail bound are about $0.000119$
and $0.0000724$, while $c_1\approx-0.00042083638$.
For the bracket signs the script allows the error
$10^7t^2/(1-t)$ in the linear approximation $c_0+c_1t$.

The even-coefficient comparison tests the ray integrals
against the exact pencil calculation, just as the comparison
at $B$ in Lemma~\ref{lem:checkB} tests the two continuations
from opposite ends of the real critical values. The count here
uses the strict derivative and endpoint bounds. Since
$\sqrt{512/7000}<9/32$, there is exactly one exterior zero.
At the zero \(I'(h)=tJ'(t)/2<0\).

\subsection*{The angular return map}
Now use unit polar directions \((\cos\theta,\sin\theta)\), so \(r\)
is the ordinary radius. Use the corresponding \(F,U,V\) in
\eqref{farradius} and the branch starting at \(q=F^{-1/4}\).
Compared with the signed charts its modulus increases by at
most \(\sqrt2\). Thus \(|q|<43\), and \(|q|>1/10\) throughout
the same complex \(s\)-disk. For the lower bound, substitution
of \(|q|\le1/10\), \(|s|<0.22\), \(F<16,\ |U|<160,\ |V|<2\)
would make the left side of \eqref{farradius} smaller than 1
in absolute value. Cauchy's estimate on circles of radius
\(0.02\) gives \(|q_s|<2200\) for \(|s|\le0.18\).

Use \(s=(-H)^{-1/4}\) as the coordinate transverse to rotation
and put
\[
 Z=-s^4rH_r=4Fq^4-3Usq^3-2Vs^2q^2,\qquad
 f=s^3B,\quad g=s^3H_x .
\]
In \(f,g\) substitute \((x,y)=q(\cos\theta,\sin\theta)/s\)
and cancel powers of \(s\). Both extend holomorphically to
\(s=0\). The sums of absolute monomial coefficients of \(B\)
and \(H_x\) are each less than 100 by Lemma~\ref{lem:coeff}.
It follows that \(|f|,|g|<10^7\) on \(|s|\le0.18\).
Differentiating \(H=-s^{-4}\) gives
\[
 Z^{-1}=(1-s q_s/q)/4,\qquad |Z^{-1}|<1000 .
\]
On real \(s\) the quantity \(Z\) is positive, since it starts
at 4 and cannot vanish.

Let \(\phi\) be clockwise angle, with \(\theta=\theta_0-\phi\).
In real time the angular speed is
\((Z+\epsilon q\sin\theta\, f)/(s^2q^2)>0\) in this region
for \(|\epsilon|\le10^{-30}\) and \(s>0\). Since
\(\dot H=\epsilon H_xB\), the exact scalar equation is
\[
 \frac{ds}{d\phi}=\epsilon s\,G(\theta,s,\epsilon),\qquad
 G=\frac{q^2gf}{4(Z+\epsilon q\sin\theta\, f)} .
\]
For real angles and complex \(|s|\le0.18,\ |\epsilon|\le10^{-30}\),
the denominator inside parentheses has reciprocal of modulus
less than 2000. Thus \(G\) is holomorphic in both variables and
\(|G|<10^{21}\).

For \(|s_0|\le0.15\), a turn of the scalar equation stays well
inside the domain, by the bound
\(|s(\phi)|\le |s_0|\exp(7|\epsilon|10^{21})<1.0001|s_0|\)
for \(s_0\ne0\). The zero solution stays zero. For real parameters
and \(s_0>0\) the reverse bound \(s(\phi)\ge s_0\exp(-7|\epsilon|10^{21})\)
prevents escape to infinity. The angular speed stays positive, so
the turn takes finite time. The one-turn
map \(S(s_0,\epsilon)\) is therefore holomorphic in the two
initial parameters. Define
\[
 \Delta(s_0,\epsilon)=-4\,\frac{S(s_0,\epsilon)-s_0}
                                  {\epsilon s_0}.
\]
The apparent singularities are removable, by integrating the
scalar equation or its logarithmic derivative. The growth
bound gives \(|\Delta|<10^{23}\) on the bidisk.
To evaluate at \(\epsilon=0\), the first variation of the
height displacement is
\(\oint B\,dy=-I(h)\) by clockwise orientation. Since
\(ds/dh=s^5/4\),
\[
 \Delta(s,0)=J(\sqrt{512}\,s^2).
\]
For \(|\epsilon|\le10^{-1000}\), Cauchy's power-series bound
in \(\epsilon\) gives
\[
 |\Delta(s,\epsilon)-\Delta(s,0)|
 \le 10^{23}\frac{10^{-970}}{1-10^{-970}}<10^{-946}
 \qquad (|s|\le0.15).
\]
Cauchy's derivative bound on \(s\)-circles of radius \(0.02\)
then makes the error in \(\partial_s\Delta\) less than \(10^{-944}\)
for \(|s|\le0.12\).

On \(0\le s\le10^{-32}\), \eqref{farderiv} and \(c_0>10^{-63}\)
give \(\Delta(s,\epsilon)>10^{-64}\).
For \(s\ge10^{-32}\) with \(\sqrt{512}\,s^2\le9/32\),
which implies \(s<0.12\), we have
\[
 \partial_s\Delta(s,\epsilon)
 \le -2\sqrt{512}\,s\,(0.00020)+10^{-944}<0.
\]
Both bracket signs persist. On the positive horizontal ray
this gives exactly one fixed point for \(0<|\epsilon|\le10^{-1000}\)
in the indicated range of positive \(s\). Its multiplier is
\(1-\epsilon s\,\partial_s\Delta/4\). It is positive by
the variational equation for the scalar flow. It exceeds one
for \(\epsilon>0\) and is less than one for \(\epsilon<0\).

\subsection*{Excluding excursions}
A periodic orbit meeting \(H\le-7000\) can be followed clockwise
from the meeting point to the positive horizontal axis and then
for one full turn. The growth bound above shows that throughout
both pieces
\[
 s\le(1.0001)^2\,7000^{-1/4},\qquad
 \sqrt{512}\,s^2<9/32 .
\]
On the axis this range is an entire unbounded radial interval,
by the one-interval superlevel property and the strict radial
monotonicity on the outer branch. On this whole interval
\(\dot y<0\) by the positive clockwise speed. All crossings are
transverse and downward. Two distinct crossings are impossible for a
simple closed orbit, since successive transverse crossings along
the ray must alternate between entering and leaving the interior.
Thus the two section points coincide and give the one-turn fixed
point just counted. Conversely the orbit through that fixed point
meets \(H\le-7000\) by \eqref{farbracket}.
This proves Proposition~\ref{prop:far}.\hfill\(\square\)

%% file: proof/assembly.tex
\section{Proof of the main theorem}\label{sec:computations}
\begin{proof}[Proof of Theorem~\ref{thm}]
Every periodic orbit either stays in $H\ge-8192$ or meets
$H\le-7000$. The 29 orbits from Proposition~\ref{prop:finite}
stay strictly above $-7000$. The one from
Proposition~\ref{prop:far} crosses below $-8192$ and stays
there for a full turn by the bound on $s$. Thus the two counts
are disjoint and exhaustive. The far orbit surrounds all the
finite ones by its radial graph and the one-interval property
of the superlevel set.

As $h$ increases to zero, the pocket disks expand and the outer
disks shrink. To compare an outer disk with a pocket disk at a
different height, take a height closer to zero than both. At this
height the two disks are nested. Hence every outer disk encloses
every pocket disk. A merged disk lies in every negative superlevel
set and misses the pocket disks, where $H<0$. Every cap disk is
inside every merged disk. Each finite orbit separates the two
boundary ovals of its annulus, so these disk inclusions pass to
the orbits. This gives the configuration in Figure~\ref{fig:nesting}.

For each finite cycle the sign of the logarithm of its transverse
multiplier is the sign of $\epsilon\sigma I'$. Classifying the 29 rows of
Table~\ref{tab:intervals} by this rule and including the exterior
repeller gives Table~\ref{tab:counts} for
positive $\epsilon$. All stabilities reverse for negative
$\epsilon$. Every orbit is hyperbolic and hence isolated.
\end{proof}

\subsection*{Scales and scope}

The small coefficients play different roles. The shift $\eta$
in the density selects the exterior zero. The much smaller
$|\epsilon|$ makes the higher-order effects negligible in the
estimates for this particular field. The search resolved 80
decimal places in the input, and the endpoint values of $P$
for some brackets are of order $10^{-90}$ or smaller.
Ordinary trajectory plots would scarcely distinguish the
cycles from Hamiltonian ovals. The count relies on signed
bounds for integrals, even when the oval changes too little
for a visible displacement.

Several constants leave considerable slack. The exclusion
threshold $10^{-114}$ lies below the certified magnitudes
off the brackets and away from collapse. The saddle strips
of half-width $10^{-600}$ are thick enough to contain an
orbit that comes within $2q$ of a saddle height and thin enough
that the error in the integral is below $10^{-122}$.
The choice $0<|\epsilon|\le10^{-1000}$ suffices for both the
oscillation bound $q=10^{-960}$ and the multiplier estimates.
The overlap $-8192\le H\le-7000$ avoids any need to match
return maps at a cutoff. The coefficient tolerance
$|\epsilon|10^{-250}$ below is also a sufficient bound.
We do not optimize these constants.

Lemma~\ref{lem:orbitlength} applies in every degree. Affine
pairing here uses a quartic with four real intersections on
each line of a pencil and a density of degree at most two.
The cancellations across a loop and the balance of two
exterior coefficients depend on the fitted data. The method
therefore gives no rule for adding cycles in higher degrees
or near a single equilibrium. Theorem~\ref{thm} improves
the quartic lower bound of 28 in~\cite{PT19} by inclusion
of the cubic class. The exact count holds in the small
perturbation regime specified here. It gives no upper bound
for $\mathcal H(3)$ or $\mathcal H(4)$.

%% file: proof/nearby.tex
\clearpage
\section{An open set with the same exact count}\label{sec:nearby}
The following estimate is conservative. It uses the monomial
coefficients of both equations, including the two constant terms.
The interior of the closed coefficient box below is an open neighborhood
of the field in Theorem~\ref{thm} when $\epsilon=10^{-1000}$.

\begin{corollary}[Coefficient box]\label{cor:box}
For fixed $0<|\epsilon|\le10^{-1000}$, change each of the
20 real coefficients of $W_\epsilon$ by at most
$|\epsilon|10^{-250}$ in absolute value. The resulting field
has exactly 30 hyperbolic limit cycles, with the same nesting and
stabilities as $W_\epsilon$, and no other periodic orbits.
\end{corollary}

\begin{proof}
Write the new field as
$J\nabla H+\epsilon E$ with $J(u,v)=(-v,u)$ and
$E=(B,0)+\lambda F$, where $\lambda=10^{-250}$ and both
components of $F$ are cubics or lower with coefficients bounded
by one in absolute value. Keep the height function $H$ unchanged.

\paragraph{Bounded heights.}
In the box of Section~\ref{sec:exhaustflow},
$|E|<10^{24}$ and $\|E'\|<10^{18}$. Indeed the coefficient
sum in absolute value of $B$ is less than one. Along trajectories
$dH=\epsilon(E_1\,dy-E_2\,dx)$, and
$\left|\operatorname{div}E-\widehat D\right|
 \le 60\lambda R^2<10^{-234}$.
The length bound, the height oscillation bound and the equilibrium
bounds of that section therefore still hold. The divergence keeps
its strict sign in each collapsing disk. On any periodic disk
$\Omega$ in the box,
\[
 \left|\int_\Omega\widehat D\,dx\,dy\right|
 \le 4R^2\,10^{-234}<10^{-218}.
\]
Adding this to the strip error still gives less than $10^{-114}$.
Thus every bounded-height cycle lies in one of the 29 intervals.
The speed and tangent estimates in the hyperbolicity argument
hold with $E$ in place of $(B,0)$. Replacing the density by
$\operatorname{div}E$ in the time integral adds an error less
than $10^{-234}\cdot 10^9\cdot 2\cdot 2\cdot10^{100}
<10^{-123}$. This preserves the signs and uniqueness.
The original deformed endpoint ovals still trap an orbit since
their normal determinant divided by $\epsilon$ changes by at most
$2\lambda\sup |F|<10^{-225}$. Their order and disk inclusions
are unchanged.

\paragraph{The unbounded region.}
In Section~\ref{sec:exhaustfar} set
$\mathbf f=s^3E,\ \mathbf g=s^3\nabla H$ and replace $G$ by
\[
 \frac{q^2\,\mathbf g\cdot\mathbf f}
 {4\big(Z+\epsilon q(\sin\theta\, f_1-\cos\theta\, f_2)\big)} .
\]
Here the dot product extends bilinearly to complex arguments.
For complex $|\lambda|\le 1$ the sum of the absolute monomial
coefficients of each $E_j$ is less than 11. The sums for $H_x,H_y$
are less than 100, by Lemma~\ref{lem:coeff}.
Since $|q|<43$, each component of $\mathbf f,\mathbf g$ has
modulus less than $10^7$. The reciprocal bound 2000 for the
parenthesized denominator still holds, giving
$|G|<43^2\cdot 2\cdot10^{14}\cdot2000/4<10^{21}$.
Thus the normalized one-turn displacement
$\Delta$ is holomorphic in $\lambda$ as well, and bounded by
$10^{23}$ on the same bidisk, uniformly for $|\lambda|\le1$.
Cauchy's bound shows that changing $\lambda$ from zero to
$10^{-250}$ changes $\Delta$ by less than $10^{-226}$ and
$\partial_s\Delta$ by less than $10^{-224}$ on $|s|\le 0.12$.
The signs near zero and at the endpoints of \eqref{farbracket},
the strict decrease beyond $10^{-32}$ on the stated interval,
and the excursion argument all persist. The unique exterior
cycle has unchanged stability and surrounds the bounded ones.
\end{proof}

%% file: proof/formal.tex
\clearpage
\section{Reproducibility and scope of the Lean verification}\label{sec:lean}

\subsection*{Reproducing the calculations}
The supplement contains the exact field, the verification
programs and the earlier search code. The tested versions
are Python~3.14.3, Python-FLINT~0.9.0 with Arb ball
arithmetic~\cite{Arb} and Lean~4.30.0~\cite{Lean}.
From the directory containing \texttt{main.tex}, run
\begin{center}\texttt{python -I -B verify.py}\end{center}
The checks take a few minutes on the test machine.
The command verifies the checksums, matches the Lean
inputs to the rational data, recomputes the numerical
enclosures, rebuilds the Lean project and rechecks its
declarations with \texttt{leanchecker}. It does not run the
searches or use the figures as evidence.

For the numerical part alone run \texttt{python -I -B proof/replay.py}.
The finite computation uses 1,550-bit arithmetic. It recomputes
the integers and signs in \texttt{rootsabc.txt} and checks
Table~\ref{tab:intervals}. All decisive comparisons use exact
arithmetic or outward-rounded enclosures. The saved transcript
\texttt{proof/replay.txt} lets the reader compare runs.
No numerical integration of an orbit is required.

\paragraph{Using the coefficients.}
In \texttt{proof/}, \texttt{field.txt} gives the factored
system and \texttt{monomials.txt} gives both cubics as integer
ratios. In that directory the Python statements
\begin{center}
\begin{tabular}{@{}l@{}}
\texttt{from cubic30 import coefficients}\\
\texttt{dx, dy = coefficients()}
\end{tabular}
\end{center}
give dictionaries of exact fractions keyed by the exponents
$(i,j)$ of $x^iy^j$. Omitted entries are zero. The 29 finite
brackets contain the entire height ranges of the cycles.
Bracket~\eqref{farbracket} refers to a single ray crossing.

\subsection*{What Lean proves}
The main formal checks are the nine polynomial decompositions
and divergence identities in \texttt{Periods.lean} and the
rational inequalities in \texttt{Margins.lean} and
\texttt{Exterior.lean}. The Python check compares the
exterior coefficient balls with the bounds used by Lean.
Other modules check the expanded cubics, the divergence,
critical-point interval arithmetic, the affine coefficients
and the integer brackets.

The counting theorem \texttt{Cubic30.Census.exactCount} is
combinatorial. Its input \texttt{FlowBounds} assumes that
all orbits are located, that each finite band contains an
orbit, that the basin argument applies there, and that
the exterior orbit exists and is unique. It also assumes
the signs of the logarithms of the transverse multipliers.
From these hypotheses Lean enumerates 30 distinct orbits
with the stability counts in Table~\ref{tab:counts}.

Lean does not derive these hypotheses from the differential
equation. The analytic interpretation of the polynomial
identities, the validated continuation and integration,
and the arguments for existence, exclusion, hyperbolicity,
nesting and persistence are outside the formalization.

\paragraph{Use of generative tools and author verification.}
OpenAI Codex assisted with the Lean formalization, verification
code, figures, manuscript preparation and revision. Codex ran
the verifier and compared its output with the supplied transcripts.
The authors report no personal checks of the mathematical
arguments or computations.
\clearpage